\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\N}{\mathbb{N}_0}
\title{No Universal Dilation for Exact Additive Complements}
\author{Luke Thomas Patton\\{\small Independent researcher, Auckland, New Zealand}\\{\small \href{mailto:luke.thomas.patton@gmail.com}{luke.thomas.patton@gmail.com}}}
\date{19 December 2026}
\hypersetup{pdftitle={No Universal Dilation for Exact Additive Complements},
pdfauthor={Luke Thomas Patton},pdfkeywords={additive complements, counting functions, dilations}}
\begin{document}
\maketitle

\begin{abstract}
Chen and Fang proved that a divergent dilation can be chosen for each exact additive pair. We show that no single dilation works for all pairs. More strongly, for any countable family of divergent dilations, there is one exact pair and a common sequence of cutoffs along which both counting-function ratios tend to infinity for each fixed dilation. The proof uses a sparse sequence and residue grids. Lean~4 verifies the common-sequence theorem and its consequence for a single dilation.
\end{abstract}
\noindent\textbf{Keywords:} exact additive complements; counting functions; dilations.\quad
\textbf{MSC 2020:} 11B13.

\section{The question and the result}
For a set \(A\subseteq \N\), write \(A(x)=\#(A\cap[0,x])\) for real \(x\ge0\). Infinite sets \(A,B\subseteq\N\) are \emph{exact additive complements} if their sumset contains every sufficiently large integer and \(A(x)B(x)/x\to1\). A theorem of Narkiewicz, as recalled by Chen and Fang~\cite{ChenFang}, says that at the fixed dilation \(2\), at least one of \(A(2x)/A(x)\) and \(B(2x)/B(x)\) tends to one. Chen and Fang's Theorem~1 gives a divergent dilation that may depend on the pair. They asked whether there is a single function \(d(x)\to\infty\) with the analogous property for all exact pairs~\cite[p.~1208, Problem~1]{ChenFang}.

\begin{theorem}\label{main}
Let \(d_i:[0,\infty)\to\mathbb R\), \(i\in\N\), satisfy \(d_i(x)\to+\infty\) as \(x\to+\infty\). There exist exact additive complements \(A,B\) and a strictly increasing sequence of integers \(x_k\) such that for every fixed \(i\),
\[
 \min\left\{\frac{A(x_k d_i(x_k))}{A(x_k)},\,
             \frac{B(x_k d_i(x_k))}{B(x_k)}\right\}
 \longrightarrow +\infty .
\]
The ratios are taken for sufficiently large \(k\), when both denominators are positive and \(d_i(x_k)\ge1\).
\end{theorem}

The constant list \(d_i=d\) gives a counterexample to any proposed universal dilation. The common sequence does not assert uniform divergence over the entire list. For example, \(d_i(x)=\max(1,x-i)\) leaves a dilation equal to one available at every cutoff \(x\).

The construction has two parts. First, a congruence condition on a sparse sequence guarantees coverage and an upper bound on the complement count. The existence of exact complements for sufficiently fast-growing sequences is classical~\cite{Ruzsa}; the explicit grid construction below makes the proof self-contained. We then choose the sequence in batches. Each batch starts at a scale large enough for the first few dilations and adds many new elements before the scaled cutoff. Coverage forces the complement count to jump there as well.

\section{An exact pair from residue grids}
\begin{lemma}\label{grid}
Suppose positive integers \(a_j\) satisfy
\[
 a_{j+1}\ge (j+2)^2 a_j,\qquad
 a_j\equiv j\pmod{\ell}\quad(1\le\ell\le(j+1)^2).
\]
Put \(y_n=a_{n+1}-a_n\), \(m_n=n+1-\lfloor\sqrt n\rfloor\), and
\[
 A=\{a_j:j\ge0\},\qquad
 B=\bigcup_{n\ge0}\{b\in\N:y_n\le b\le a_{n+2},\ m_n\mid b\}.
\]
Then \(A,B\) are exact additive complements, and
\begin{equation}\label{lower}
 A(t)B(t)\ge t-a_1+1\qquad(t\in\N,\ t\ge a_1).
\end{equation}
\end{lemma}

\begin{proof}
Given \(t\ge a_1\), take \(n\) with \(a_{n+1}\le t<a_{n+2}\). The integers from \(\lfloor\sqrt n\rfloor\) through \(n\) form a complete residue system modulo \(m_n\). Choose \(j\) there with \(j\equiv t\pmod{m_n}\). Since \(m_n\le n+1\le(j+1)^2\), the hypothesis gives \(m_n\mid(t-a_j)\). Also \(a_j\le a_n\), so \(y_n\le t-a_j\le a_{n+2}\). This represents \(t\) in \(A+B\). Counting one ordered pair for each integer from \(a_1\) to \(t\) proves \eqref{lower}.

The \(y_n\) strictly increase and tend to infinity. For a large integer \(t\), take \(n\) with \(y_{n+1}\le t<y_{n+2}\). Grids with index below \(n\) lie in \([0,a_{n+1}]\); those with index at least \(n+2\) do not contribute. Counting the two remaining grids by interval length gives
\[
 B(t)\le a_{n+1}+1+
   \frac{a_{n+2}-y_n}{m_n}+1+
   \frac{t-y_{n+1}}{m_{n+1}}+1
 \le a_{n+1}+3+\frac{t+a_{n+1}}{m_n}.
\]
Here \(m_{n+1}\ge m_n\) and \(a_{n+2}-y_{n+1}=a_{n+1}\). Since \(t<y_{n+2}<a_{n+3}\), we have \(A(t)\le n+3\). Also
\(t\ge y_{n+1}\ge((n+3)^2-1)a_{n+1}\). Therefore
\[
 \frac{A(t)B(t)}{t}
 \le \frac{(n+3)(a_{n+1}+3)}{t}
      +\frac{n+3}{m_n}\left(1+\frac{a_{n+1}}{t}\right).
\]
The first term tends to zero and the second to one, since \(m_n/n\to1\). Equation \eqref{lower} gives the reverse bound. The limit passes to real \(x\) by flooring. Finally \(A(t)=O(\log t)\) from \(a_{j+1}\ge4a_j\), so \eqref{lower} implies that \(B\) is infinite as well.
\end{proof}

\section{Batches force simultaneous jumps}
\begin{proof}[Proof of Theorem~\ref{main}]
Define \(J_0=0\) and \(J_{k+1}=(k+2)(J_k+1)\). Batch \(k\) consists of indices \(J_k\le j<J_{k+1}\). Set
\[
 R_k=2(J_{k+1}+2)^4,\quad
 D_k=4(k+2)J_{k+1}R_k^{J_{k+1}},\quad
 W_k=(J_{k+1}^2)!.
\]
Choose positive integers \(H_k\), divisible by \(W_k\), so large that \(H_{k+1}>D_kH_k\) and \(d_i(H_k)\ge D_k\) for all \(i\le k\). At stage \(k\) choose a sufficiently large multiple of \(W_k\): the lower bound from the preceding stage is fixed, and each of the first \(k+1\) functions eventually exceeds \(D_k\). For \(j\) in batch \(k\), define \(a_j=H_kR_k^j+j\).

The divisibility of \(H_k\) gives the congruence in Lemma~\ref{grid}. To see the growth condition, write \(b_j=H_kR_k^j\). We have \(j\le b_j\), hence \(a_j\le 2b_j\). The scales \(H_k,R_k\) increase, so \(b_{j+1}\ge R_k b_j\) even at a boundary. Since \(R_k\ge 2(j+2)^2\) within batch \(k\), \(a_{j+1}\ge (j+2)^2a_j\).

At \(x_k=H_k\), later terms in the current batch satisfy \(a_j>H_k\) for \(j>J_k\); no future batch contributes. Thus \(A(H_k)\le J_k+1\). At \(T_k=D_kH_k\), the first term of the next batch is larger than \(T_k\); every earlier term is at most \(2H_k R_k^{J_{k+1}}\le T_k\) by monotonicity of the scales. Hence \(A(T_k)=J_{k+1}\), and \(A(T_k)\ge(k+2)A(H_k)\).

For large \(k\) we have \(H_k\ge a_1\). Combining \eqref{lower} with \(T_k\ge 2H_k\) gives \(J_{k+1}B(T_k)\ge T_k/2\). On the other hand \(B(H_k)\le H_k+1\le2H_k\). The definition of \(D_k\) implies
\[
 B(T_k)\ge \frac{D_kH_k}{2J_{k+1}}\ge (k+2)\,2H_k
          \ge (k+2)B(H_k).
\]
For \(i\le k\), \(H_kd_i(H_k)\ge T_k\). Both counting functions are nondecreasing, so both ratios at \(H_k\) are at least \(k+2\) once their denominators are positive. For each fixed \(i\) the inequality therefore holds eventually on this one sequence.
\end{proof}

\section*{Formal verification}
The common-sequence theorem and the negative answer to Problem~1 were
independently replayed in Lean 4.19.0 from the supplied formal development.
The checked declarations are \texttt{Dilation.common\_sequence} and
\texttt{Dilation.chen\_fang\_problem\_1}. The written proof uses an
asymptotic form of the grid estimate and an equivalent choice of scales; it is
not a line-by-line transcription of the Lean proof.

\section*{Acknowledgments and contributions}
I thank Aran Seán Ziegler and Logan R. Chalmers for helping initiate this
project. The proof architecture and Lean source used here came through
Ziegler's project handoff.

\paragraph{AI disclosure.}
OpenAI's ChatGPT assisted in developing the written exposition, checking
arguments, replaying the supplied Lean formalization, and drafting and editing
the manuscript.

\end{document}